\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Stabilization and Digit Sums in Integer Complexity}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\suppfile}[2]{#2}
\begin{document}
\title[Stabilization in integer complexity]{Stabilization and Digit Sums in Integer Complexity}
\author{Luca Blanchi}
\date{December 30, 2026}
\subjclass[2020]{Primary 11Y16; Secondary 11A63, 11B83}
\keywords{Integer complexity, stable defect, generalized integer complexity, digit sums}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Let $c(n)$ be the least number of ones needed to express $n$ by addition and multiplication. We show that the total decrease of $c(3^hn)-3h$ and the first index at which it reaches its minimum are both unbounded, answering a question of Altman. Both are $O(2^D)$ in the stable defect $D$, and both exceed a constant times $\log\log n$ along the same sequence. These bounds persist when only additions of one are allowed, although this restriction can increase the stable cost by an unbounded amount. The proof traces the lower of two widely separated digit blocks along a single path in an optimal formula. In Zhang's model with base $b$, savings of order $2^D$ occur at every prescribed positive delay. For prime powers $b$ the delay can grow exponentially in $D$. We also improve Zhang's logarithmic bounds and disprove his conjectured formulas for powers of six and ten.
\end{abstract}
\maketitle

\section{The cost of a shift}
Let $c(n)$ be the fewest ones needed to write $n$ using addition and multiplication. Multiplying by three costs at most three more ones, but can cost fewer. For instance, $107$ costs $16$ and $321$ costs $18$. How many shifts can it take to realize the full saving? How large can that saving be?

We consider three costs $f$. In each case we count leaves of a formula, charging repeated subexpressions separately.
\begin{itemize}
\item In the classical models $f=c$ or $c_1$, where $c_1$ allows only additions of one. A shift multiplies by $b=3$ at cost $a=3$.
\item In Zhang's model \cite{zhang}, $f=c_b$ counts copies of a fixed $b\ge2$ in a formula for a positive multiple of $b$, with arbitrary sums and products. A shift multiplies by $b$ at cost $a=1$.
\end{itemize}
Put
\[
 f_h(n)=f(b^hn)-ah,\qquad f_*(n)=\min_{h\ge0}f_h(n),\qquad
 D(n)=f_*(n)-a\log_b n.
\]
The sequence $f_h(n)$ decreases weakly and is bounded below by $a\log_b n$, by Selfridge's bound \cite{az} or, for Zhang's model, by induction on formulae. Write $K(n)$ for the first minimizing shift, $\Delta(n)=f(n)-f_*(n)$ for the saving and $\delta(n)=D(n)+\Delta(n)$ for the ordinary defect. We call $D(n)$ the stable defect. In the classical models $f_*(1)=0$.

\begin{theorem}\label{main}
In the classical models, $K,\Delta\ll2^D$. On a common sequence in both models,
\[
 \min(K(n),\Delta(n))\gg\log\log n,\qquad D(n)\ll\log\log n.
\]
Moreover
\[
 \limsup_{n\to\infty}\frac{(c_1)_*(n)-c_*(n)}{\log_2\log_3 n}\ge0.444 .
\]
\end{theorem}

This answers the unboundedness and upper bound parts of Altman's Question 5.1.11 \cite{thesis}, also posed in \cite[Question 2]{alg}. The last inequality shows that restricting addition to increments can change even the stable cost by an unbounded amount. We also give an explicit family separating the compact sets of Arias de Reyna \cite{arias}.

Altman also asked for the natural density of unstable integers, those with $K(n)>0$. This remains open. The companion paper \cite{counting} determines how often instability occurs among integers of bounded stable defect.

Altman and Arias de Reyna \cite[references 6 and 8]{aa} list work in preparation on other bases and on the complexity of $q3^k+r$. Here we use Zhang's convention of counting copies of the base itself.

Zhang's Question 3 asks about eventual stability, which follows from monotonicity and integrality \cite{stable}. The saving can be exponentially large in the stable defect even if the very first shift realizes it in full.

\begin{theorem}\label{zhangmain}
In Zhang's model, at stable defect at most $D$, both delay and saving are $O_b(2^D)$. For every fixed $r\ge1$ the maximum saving subject to $K=r$ is $\asymp_{b,r}2^D$ as $D\to\infty$. If $b$ is a prime power, the maximum delay is $\gg_b 2^{2D/5}$. In base two every positive delay occurs with saving one.
\end{theorem}

The proofs turn on the form of an optimal formula for $Ub^k+V$ when the two blocks of digits are far apart. At a multiplication, only one factor can contribute digits to both blocks. Following this factor down the formula leaves a single path along which the lower block is assembled. Each addend is multiplied by a divisor of the upper block, and these divisors are nested. By choosing $U$ and $V$ we can make this restriction costly until a prescribed shift.

The simplest example is a copy of the same block, $U=V=n$. For large $k$, replacing $n>1$ by $n(1+3^k)$ preserves the entire sequence of classical savings. In Zhang's model, replacing $n$ by $n(1+b^k)$ increases the delay by exactly one if $n>b$ and $b^2\nmid n$. Both assertions follow from the same divisibility constraint on the multipliers of the lower block.

Section \ref{small} bounds the number of digits before carrying, which determines how wide a gap suffices in Section \ref{blocks}. Section \ref{classical} proves Theorem \ref{main}, and Sections 5 and 6 prove Theorem \ref{zhangmain}. We then describe the limit points of Zhang's defects and treat his questions on ordinary complexity. The appendix collects further applications to sparse ternary expansions and to computing the classical costs.

\section{Formula trees and digit sums}\label{small}
Write $s_b(n)$ for the digit sum in base $b$. We shall need a bound on the number of digits counted with multiplicity even before the last carries are performed.

\subsection{The cost of an addition}
Products add defects. At a sum with operands $u\ge v$ the defect increases over that of $u$ by $f(v)-a\log_b(1+v/u)$. Equivalently, the charge above the sum of both defects is $a\log_b(uv/(u+v))$.

In the classical models write optimal subformulae of values two through four as products of twos and threes. Above four each sum raises the defect over the larger operand by more than $1/10$. For nonunit operands use $uv/(u+v)\ge6/5$, and for a unit use $u\ge4$. Each two costs defect $2-3\log_3 2>1/10$.

In Zhang's model replace $2+2$ by $2\cdot2$ in base two. The charge $\log_b(uv/(u+v))$ is smallest at $2+4$ in base two and at $b+b$ otherwise. Its minimum is $\kappa=\log_2(4/3)$ in base two and $\kappa=1-\log_b2$ otherwise. A normalized formula of defect $x$ therefore has at most $x/\kappa$ sums. Expanding all sums gives at most $2^{x/\kappa}$ powers of $b$. In particular every nonpower has defect at least $\kappa$.

Altman's low-defect polynomials \cite{low,alg} describe the classical formulae at bounded defect. We use the following tree representation in all three models. Freeze the smaller operand $d_w$ of each remaining sum and flatten products. Apart from the classical input one, the result is a rooted tree
\begin{equation}\label{tree}
 F_v=A_v b^{e_v}\prod_{w\text{ child of }v}(F_w+d_w),\qquad e_v\ge0 .
\end{equation}
Classically $A_v$ collects twos, and $d_w=1$ for $c_1$. In Zhang's model $A_v=1$. At leaves require $A_v b^{e_v}>1$. The cost is $a\sum e_v+\sum f(d_w)$ plus the cost of the twos in the classical models. The total frozen cost at defect $x$ is $O_b(x)$ by the increment formula and the bound on the number of sums. Thus only finitely many trees with constants occur at bounded defect. Expanding their coefficients into units gives a bounded number of powers of $b$. Each carry consumes $b-1$ units, so each initial exponent is a bounded distance below some final nonzero digit.

\subsection{A uniform bound}
\begin{theorem}\label{digit}
In the classical models,
\[
 s_3(n)\le (13/\sqrt2)\,2^{D(n)}.
\]
The exponent in this bound is sharp. The supremum of $s_3(n)2^{-D(n)}$ is computable and is not attained.
In Zhang's model $s_b(n)\ll_b2^{D(n)}$. In all three models $K(n)+\Delta(n)\ll_b 2^{D(n)}$.
\end{theorem}
\begin{proof}
First work with ordinary defect $x$. Collapse maximal subformulae of value at most $B$ or a pure power of $b$ into atoms. Let $J$ count the remaining sums and $E$ the total defect of the atoms, excluding unit addends. We choose $B$ and a function $g$ so that
\[
 x\ge E+J(1-\lambda/B),\qquad
 J+E-x\le\frac{\lambda(x-E)}{B-\lambda}\le g(x)-g(E).
\]
Classically take $\lambda=6$, $B=\lceil6+12(1+x)^2\rceil$ and $g(x)=x/(2+2x)$. For a unit addend use $u>B-1$ and otherwise $uv/(u+v)\ge2-4/B$. In Zhang's model take $\lambda=2b/\ln b$, $B=\lceil2\lambda(1+x)^2\rceil$ and $g(x)=x/(1+x)$. Here $v\ge b$ and $u>B/2$.

We prove $s_b(n)\le C_b2^{x+g(x)}$ by induction on $\lfloor2x\rfloor$. For $J>0$ distribute products over sums. This gives at most $2^J$ terms $u_i b^{e_i}$, each a power times a product of bounded atoms of total defect at most $E\le x-1/2$. Apply induction to each such product, counting an empty product as one digit. The sum of the digit sums before carrying between terms is at most $C_b2^{J+E+g(E)}$, as required.

For $J=0$ in Zhang's model, stripping pure powers leaves at most $x/\kappa$ factors of size at most $B$, hence digit sum $O_b((1+x)\log(2+x))$. Classically we take $C_3=13/2$.
Strip powers of three from each atom $a$, leaving $u$. If its defect is below $3/5$, then $u=2^j$ with defect at least $j(2-3\log_3 2)$ by \cite[Theorem 48]{az} applied to ordinary complexity. Thus $\log_3 u\le6\delta(a)$. Otherwise $\log_3 u\le(5/3)\delta(a)\log_3 B$. Consequently
\[
 s_3(n)\le2(1+x\max(6,(5/3)\log_3 B))\le(13/2)2^{x+g(x)}.
\]
For reproducibility, the last elementary inequality on $[0,16]$ is checked by the following rational test. For $i=0,\ldots,1599$ put $v=i/100$, $w=v+1/100$, $B'=\lceil6+12(1+w)^2\rceil$. Take the least integer $j$ with $3^j\ge(B')^{100}$. Then
\[
 2(1+w\max(6,j/60))\le(13/2)\sum_{r=0}^{50}\frac{((v+g(v))\,693/1000)^r}{r!}.
\]
Here $0.693<\ln2$ follows by summing the first three terms of $2\sum_{j\ge0}3^{-2j-1}/(2j+1)$. The \suppfile{stabilization-integer-complexity-proof.zip}{verification files} in \texttt{anc/} include \suppfile{stabilization-integer-complexity/verify_digit_bound.py}{\texttt{verify\_digit\_bound.py}} for this test.
For $x\ge16$ use $B\le3^{2x}$ and compare the resulting quadratic bound at 16 and its logarithmic derivative thereafter.

Apply the estimate at $b^Kn$ to obtain the stable digit bound. It remains to control the shift, since Horner gives $\Delta+D\le s_3(n)$ classically and $\Delta+D\le s_b(n)-1$ in Zhang's model.

\emph{Classical shifts.}
Take $N=3^Kn$ for $n>1$. Use the same expansion, with a single term if $J=0$. If $K>0$, some raw exponent $e_i$ (before expanding bounded coefficients) must be zero. Otherwise the formula can be divided by three at a saving of at least three. Indeed a marked power $3^r$ can be reduced at cost saving three, omitting a factor $3$ entirely in a product. In a product at least one factor has all exponents positive, and in a sum both do. An isolated $3$ saves only two, which suffices in each branch of a sum. The entire expression cannot be an isolated $3$. This contradicts minimality of $K$.

There are at most $10D$ bounded nonpower atoms, since the least positive defect for nonunits is $2-3\log_3 2$ \cite{az}. Expanding the coefficients into digits therefore leaves a unit at a position at most $10D\log_3 B$. Each ternary carry decreases the count by two and moves a unit up just one place. Following this unit through the carries gives the explicit bounds
\[
 K\le 10D\log_3 B+\frac{13}{2\sqrt2}\,2^D,\qquad
 \Delta\le\frac{13}{\sqrt2}\,2^D-D,
 \qquad B=\lceil6+12(1+D)^2\rceil.
\]
To bound $K$ before computing the stable cost, replace $D$ throughout its upper bound by $\delta(n)$ or by $s_3(n)$. For $n=1$ the first minimizing shift is one.

\emph{Shifts in Zhang's model.}
At the first minimizing shift $K>0$ the formula cannot be divided by $b$ saving a leaf. In any such formula with $j$ sums the least exponent in the full expansion is at most $\max(1,j)$. At a sum one child must resist division, since dividing both would save two leaves. At a product both must, neither can be a leaf, and both must contain sums, so induction adds the bounds. Replacing the small factors by coefficient digits raises a selected minimum by at most $(D/\kappa)\log_b B$ after accounting for pure powers. The remaining $O_b(2^D)$ units need at most that many carries to reach positions at least $K+\max\{j:b^j\mid n\}$. This proves the claim. Using the full expansion alone gives the effective bound $K\le1+j+2^j$ with $j=\lfloor\delta(n)/\kappa\rfloor$.
\end{proof}

\subsection{The ternary constant}
Multiplication by $3^r+1$ for $3^r>n$ doubles the digit sum while increasing stable defect by strictly less than one, by multiplying shifted formulae. This proves nonattainment. The product of $3^{2^i}+1$ for $0\le i<j$ has digit sum $2^j$ and defect at most $j$, proving sharpness.
For comparison, $2^{15}(3^{10}+1)$ costs at most $61$ and has digit sum $32$, giving a lower bound greater than $5.2484$ for the supremum.

For fixed classical trees in \eqref{tree} the digit sum takes only finitely many values, each on an effectively Presburger definable set of parameters. Indeed expand the fixed coefficients into units. At each carry choose three equal affine exponents and replace them by one exponent increased by one. The number of steps is bounded by the initial unit count. At termination require no triple equal. All tests are linear.

To compute the supremum in Theorem \ref{digit}, replace $g(x)$ by $\epsilon x/(1+x)$ for rational $0<\epsilon<1$ and use $B=\lceil6+6(1+x)^2/\epsilon\rceil$. The same induction works with prefactor the supremum of $s_3(n)2^{-\delta(n)}$ for $\delta(n)\le R$, since for sufficiently large effective $R$ the product bound above is below $2^x$ for $x>R$. Enlarge this prefactor to include every evaluation of the finite list for $R$, using formula cost in place of optimal cost. At fixed digit sum the ratio decreases weakly in each parameter, since $F_{\mathrm{root}}/3^{\sum e_v}$ does. Enumerate the finitely many coordinatewise minimal vectors by Dickson's lemma, testing exhaustion by Presburger decision. Include the ratio $1$ for stable unit cost. The resulting maximum lies between $2^{-\epsilon}$ times the desired supremum and that supremum, as ordinary and stable suprema agree by shifting.

\section{Two distant blocks of digits}\label{blocks}
In a formula for a number with a long gap in its digits, a product cannot have two factors that both span the gap. This forces the additions supplying the low digits to lie along a single path.

\begin{lemma}\label{two}
Let $U,V$ be positive integers. Consider a normalized optimal formula for $b^h(Ub^k+V)$ of defect at most $R$. If
\[
 k>2\max(\log_b U,\log_b V)+C_b2^R
\]
for a sufficiently large constant $C_b$, the formula contains a subformula $T$ followed on the path to the root by additions of $d_i$ and multiplications. Number the additions from inside out, starting immediately above $T$. If $P_i$ is the product of multipliers after addition $i$, then
\begin{equation}\label{path}
 TP_1=Ub^{k+h},\qquad Vb^h=\sum_i d_iP_i,\qquad P_{i+1}\mid P_i .
\end{equation}
Deleting $T$ leaves a formula for the lower block. Deleting the addends gives the upper block, so
\[
 f(b^h(Ub^k+V))\ge f(Ub^{k+h})+\sum_i f(d_i).
\]
In the restricted classical model every $d_i=1$.
\end{lemma}
\begin{proof}
In the proof of Theorem \ref{digit} raise the cutoff $B$ if necessary to at least $2b^{R/a}+1$. The smaller operand at every remaining sum is then an atom by the charge formula. Freeze this operand even if it is a pure power. Moving a power into a coefficient does not change its digit sum. Each coefficient spans $O_b((1+R)^2)$ places, since it uses $O_b(1+R)$ bounded nonpower atoms and frozen operands. The pre-carry count is still $O_b(2^R)$ by induction when $J>0$ and by the coefficient length when $J=0$.

Write $E$ for the greatest raw exponent and call $E-e$ the loss of a term with exponent $e$. Put $A=\log_b U$, $B'=\log_b V$. Tracking each unit through the carries puts $E$ within $W=O_b(2^R)$ of $h+k+A$, since the leading digit descends from a unit and no unit moves more than the pre-carry count. Enlarging $W$ by a constant factor, the losses lie in
\[
 [0,A+W]\quad\text{or}\quad[k+A-B'-W,k+A+W].
\]
The two groups supply exactly the upper and lower blocks, respectively, since no carry bridges the gap.

Along the descent from the root, complete each local term by choosing maximal terms in the surrounding factors and the larger operand at every ancestor sum. This preserves its loss, since the frozen operand has raw exponent zero. Thus every local loss belongs to one of the two intervals.

At a product, losses add. The gap hypothesis gives $k>A+B'+3W$ and $k>2B'-A+3W$. The first inequality prevents two small losses from adding to a large one. The second makes the sum of two large losses impossible. Hence precisely one factor of a mixed product meets both blocks, and the other factors preserve block membership. At a mixed sum the frozen addend has maximal local loss and belongs to the lower block.

Starting at the root, descend into the unique mixed factor at products, and delete the frozen addend at sums until only the upper block remains. At each step complete terms by maximal choices in the surrounding factors. The deleted addends $d_i$ contribute with multipliers $P_i$ given by all surrounding factors. In order from the innermost deletion outwards these multipliers form the stated divisibility chain. The retained formula gives the cost inequality.
\end{proof}

\subsection{Copying a block in the classical models}
Here $f=c$ or $c_1$. We use $s_3(u)\le c(u)$, since $s_3(u)\le2(1+\log_3 u)$ for $u\ge9$ and direct inspection suffices below nine.
For ordinary complexity, Altman and Arias de Reyna \cite[Corollary 5.4(3)]{aa} give the identity below for all sufficiently large $k$ and $h\ge K(n)$, by taking $a=1$ and $b=n$ in their notation. We include the shifts before stabilization and give a quantitative threshold that allows iteration.

\begin{corollary}\label{copy}
For $n>1$ and $k>2\log_3 n+C'2^{\delta(n)}$, uniformly in $h\ge0$,
\[
 f(3^hn(3^k+1))=f(3^hn)+3k+1.
\]
\end{corollary}
\begin{proof}
The product bound gives defect at most $\delta(n)+1$, so apply Lemma \ref{two}. Put $B=3^hn$ and let $T$ be the value just before the innermost deleted addition. Then $TP_1=3^kB$ and $B\ge P_1$, so $T\ge3^k$. Removing $T$ leaves a formula for $B$. Strict inequality costs at least $3k+1$ for $T$ alone. At equality $P_1=B$, forcing one addition of $1$ and no further additions. The multipliers cost at least $f(B)$ since $B>1$.
\end{proof}

\subsection{Copying a block in Zhang's model}
The smallest addend now costs one leaf but has value $b$. This changes the equality case. Locally write $c=c_b$, $c_*=f_*$ and $v(n)=\max\{j:b^j\mid n\}$. For fixed $n$ the defect of $b^hn(1+b^k)$ is bounded independently of $h,k$ by building the two terms separately.

\begin{proposition}\label{step}
For fixed $n$, $M=n(1+b^k)$ and all sufficiently large $k$, uniformly in $h\ge0$, put $B=b^hn$. Then
\[
 c(b^hM)\ge c(B)+k+1.
\]
Equality holds exactly if $B=b$ or $b^2\mid B$ and $c(B)=c(B/b)+1$. Hence $c_*(M)=c_*(n)+k+1$. If $v(n)=1$ and $n>b$, then $K(M)=K(n)+1$ and $\Delta(M)\ge\Delta(n)+1$.
\end{proposition}
\begin{proof}
In \eqref{path}, $B\ge bP_1$, so $T\ge b^{k+1}$. Equality in cost forces $T=b^{k+1}$, $P_1=B/b$, a single addition of $b$ and optimal cost for the remaining formula. Conversely use $(B/b)(b^{k+1}+b)$ with the unit multiplier omitted. Equality holds beyond the first stable shift of $n$, but at a positive first shift the preceding normalized cost is strictly larger. At zero the hypotheses on $n$ exclude equality.
\end{proof}

In particular every delay occurs. More precisely, for $d\ge1$ choose positive integers $t_1<\cdots<t_d$ successively sufficiently large and put $P_d=\prod_i(1+b^{t_i})$, $S_d=\sum_i t_i$. Then
\[
 c(b^H P_d)=S_d+d+\max(H,d)\quad(H\ge1).
\]
For the upper bound put $Q=(P_d-1)/b^{t_1}$ and define $Q'$ similarly on the tail. For $d>1$,
\[
 bQ=b+b^{t_2-t_1-1}\bigl(b(1+b^{t_1})\bigr)(bQ').
\]
Starting with $Q=1$ for one factor gives $c(bQ)\le S_d-t_1+2d-1$. Use $bP_d=b+b^{t_1}(bQ)$ and split off up to $H-1$ individual factors multiplied by $b$. For the lower bound induct from one factor using Proposition \ref{step}. Each previous positive drop forces one extra leaf at that shift, as does $H=1$ when adding a second or later factor.

\section{Classical complexity}\label{classical}
We return to $f=c$ or $c_1$, with $c$ counting ones. In the prime constructions below the base is three and $b$ denotes a coefficient. First, iterating Corollary \ref{copy} gives many integers with identical savings at every shift.

\begin{corollary}
For every fixed $n>1$, at least
\[
 \exp\left(\left(\frac1{2\ln3}-o(1)\right)(\ln\ln X)^2\right)
\]
integers up to $X$ have the same sequence $(f_h-f_*)_{h\ge0}$ as $n$. In particular this lower bound holds for the number of unstable integers.
\end{corollary}
\begin{proof}
Fix $q>3$ and $2/(q-1)<\alpha<1$. Multiply $n$ successively by $1+3^{k_i}$ with $\alpha q^i\le k_i\le q^i$, starting at a sufficiently large fixed index. Before step $i$ the logarithm to base three is at most $q^i/(q-1)+O_n(1)$ and the defect at most $\delta(n)+i$. Thus Corollary \ref{copy} applies throughout. After dividing out $n$, the ternary digits recover the subset sums of the $k_i$. Each $k_i$ exceeds the sum of its predecessors, so the smallest unexplained sum recovers the next exponent.

Stop at $\lfloor\log_q\log_3 X\rfloor$ minus a sufficiently large fixed constant. The logarithm of the number of choices is $(\ln\ln X)^2/(2\ln q)+O_{q,n,\alpha}(\ln\ln X)$. Let $q$ decrease to three after taking the lower limit. For instability use $107$, with $f(107)=16$ and $f(321)=18$ in both models, by the last-operation recurrence (cf.\ \cite{alg}).
\end{proof}

\subsection{Large delays and savings}
The idea is to put a prime in the leading block. Until the lower block reaches that prime, all the multipliers in \eqref{path} must be powers of three.
\begin{proof}[Proof of the delay and saving assertions of Theorem \ref{main}]
Let $T$ grow, $t=\lfloor\epsilon T\rfloor$ with $\epsilon>0$ sufficiently small, and choose a prime
\[
 3^{0.999T}<p<3^T,\quad p\equiv-1\pmod{3^t},\qquad b=(p+1)/3^t,
\]
with $2\lfloor\log_2 p\rfloor+s_2(p)\le3.97T$ and $s_3(b)\ge0.99(T-t)$. Indeed Maynard's lower bound \cite[Theorem 2]{may} with $x=3^T$, $q=3^t$, $x\ge q^8$, supplies $\gg_\epsilon 3^{T-3t/2}$ primes below $x$. At most $3^{0.999T-t}+1$ are too small. The binary and ternary tests discard $O(3^Te^{-cT})$ and $O(3^{T-t}e^{-c'(T-t)})$ candidates by the bounded independent digit tail bound, padding to full blocks and using $2.5\log_2 3<3.97$. Choose $\epsilon$ after these rates.

Take $k=2^{10T}$ and $n=p3^k+b$. Binary Horner gives $c_1(p)\le3.97T$. Ternary Horner starting at $p$ gives defect below $4T$ for every shift. For $h<t$, $b3^h<p$, so all multipliers in Lemma \ref{two} are powers of three. Thus
\[
 f_h(n)\ge3k+3\log_3 p+s_3(b)\ge3k+(3.987-0.99\epsilon)T.
\]
But $3^tn=p(3^{k+t}+1)+1$ gives $f_t(n)\le3k+3.97T+2$. Both conclusions follow since $\log\log n\asymp T$.
\end{proof}

\subsection{Ordinary and restricted complexity}
Arias de Reyna \cite[Section 4.2]{arias} proposed $73\cdot3^k+79$ to distinguish two compact sets associated with integer complexity and reported the ordinary cost $3k+19$ for large $k$. We show that this cost is stable and determine the restricted cost at every shift. For all sufficiently large $k$, if $n=73\cdot3^k+79$, then for every $h\ge0$,
\[
 c(3^hn)-3h=3k+19,\qquad c_1(3^hn)-3h=3k+20.
\]
Indeed $73=8\cdot9+1$ costs 13 even after stabilization. A cost of $12+3h$ for $73\cdot3^h$ would leave defect below both residual sum charges in the normalization of Section 2, forcing a product of twos and threes. Use $73(3^k+1)+6$ or Horner with $s_3(79)=7$ for the upper bounds.

This separates the two sets by the criterion in \cite[Section 4.2]{arias}. The argument does not decide the particular case $k=21$ discussed there.

A saving would leave budget five for the $d_i$ in Lemma \ref{two}, or six unit additions in the restricted case. Some multiplier must contain 73 by digit sums. Take the least exponent $u$ on such a multiplier, necessarily $u\le h$. Dividing by $3^u$ gives $79\cdot3^{h-u}=73A+R$, with $s_3(A)\le6$ and $0\le R\le5$. Indeed the remaining terms have exponents at most $u$ by nesting, and in the ordinary model each remaining summand has cost at most four and hence value at most its cost. The remainders for $h-u=0,\ldots,6$ are $6,18,54,16,48,71,67$. At seven the quotient has ternary prefix $10020122$, of digit sum eight, retained at all later steps.

\begin{proof}[Proof of the limsup in Theorem \ref{main}]
Fix small $\epsilon>0$. Put $B=\lfloor(1-\epsilon)T\rfloor$, $L=\lfloor(1-\epsilon/2)T\rfloor$ and choose $b=3^M\in[T^2,3T^2)$. There is a prime $3^T<p<2\cdot3^T$ with
\begin{align*}
 c(p)&\le(3.556+\epsilon)T,\qquad s_3(p+b)>B,\\
 b3^t\bmod p&>B\quad(0\le t\le T-M+L),\qquad
 s_3(\lfloor3^{T+L}/p\rfloor)>B.
\end{align*}
The first bound holds for every such prime once $T$ is large. Indeed Konyagin and Oganesyan \cite[Theorem 1]{ko} give $c(n)\le(C_{\mathrm{avg}}+o(1))\ln n$ with Amano's constant \cite[Theorem 4]{amano}, where $C_{\mathrm{avg}}\ln 3<3.556$. The second test excludes $O(3^Te^{-c_\epsilon T})$ candidates by ternary digit counting. For the third, each positive $b3^t-r$, $0\le r\le B$, excludes at most two such primes, hence $O(T^2)$ in all. For the last, each quotient between $3^L/2-1$ and $3^L$ occurs on an interval of length $O(3^{T-L})$, and exponentially few as a fraction have digit sum at most $B$. Apply the prime number theorem.

Put $k=2^T$ and $n=p3^k+p+b$. The expression $p(3^k+1)+b$ gives $c(n)\le3k+(3.556+\epsilon)T+1+3M$. If $(c_1)_*(n)\le3k+3\log_3p+B$, apply Lemma \ref{two} with $R=B$ at a minimizing shift. At most $B$ unit additions remain. As above, some multiplier contains $p$, and division at its least exponent gives $(p+b)3^t=pA+R'$ with $s_3(A)\le B$, $0\le R'\le B$. The remainder test forces $t>T-M+L$. But $A=3^t+\lfloor b3^t/p\rfloor$ has no carry into the leading digit and the second term retains the forbidden quotient prefix. This contradiction proves the assertion on letting $\epsilon$ tend to zero.
\end{proof}

\section{Stabilization in Zhang's model}
Throughout this section $c=c_b$, $c_*=f_*$ and $v$ denotes the order of divisibility by $b$. For example, $30$ costs seven copies of $2$, and so does $60$. The upper bounds follow from $30=2+2(2+2(2+4))$ and $60=(2+4)(2+8)$. By the charge bound in Section \ref{small}, six leaves can produce only $64$ or a value at most $48$. For $30$ the last operation must be a sum, with smaller summand $2$ or at least $4$. In the former case the other summand $28$ needs at least six leaves since a five-leaf formula of positive defect has value at most $32\cdot3/4$. In the latter the product of the summands is at least $104>2^6$.

Proposition \ref{step} lets us prescribe the delay. We now vary the saving independently, first making it large and then keeping it equal to one.

\subsection{Exponential savings at a fixed delay}
For an integer $d\ge1$, let $m=2^d$ and choose $G,s,k$ successively large. Set
\[
 q=\prod_{i=0}^{d-1}(1+b^{G2^i})=\sum_{j=0}^{m-1}b^{Gj},
 \quad B=b(1+qb^s),\qquad N=B(1+b^k).
\]
Then $D(bq)\le d$ by supplying one factor $b$ to each binomial after shifting. Also $B$ is stable with $c(B)=s+c_*(bq)+1$. Indeed the upper bound holds for $s\ge K(bq)$ and \eqref{path} requires at least one addend besides the upper block at every shift. Thus $K(N)=1$ and $D(N)\le d+2$.

We show $\Delta(N)\ge m-d-1$. Assume $\Delta(N)\le m$. The full expansion then has at most $M=2^{\lceil(m+d+2)/\kappa\rceil}$ terms. In \eqref{path} for $N$, let $C$ be the cost after removing $T$ and put $e=C-\log_b P_1$. Since $TP_1=b^kB$,
\[
 \sum_i c(d_i)\le e\le\Delta(N)+D(B)+1\le m+d+2.
\]
Every term for $B$ lies within $M$ places below $1$ or $1+s+jG$ for $0\le j<m$.

A nonempty $P_i$, translated by a term of $d_i$, misses position one since its translated exponents are at least two. If it meets two intervals, divide it by its least formal power. The result $U$ is a sum of at most $M$ powers with exponents $jG+w$, $|w|\le2M$, including zero and some $j>0$. There are boundedly many lists in terms of $b,d$ alone. The part at $j=0$ is at most $Mb^{2M}$ and fixes all valuations at primes dividing $b$ once $G$ is large. Thus the largest divisor $U'$ coprime to $b$ is at least $b^{G-4M}/M$. It divides $1+qb^s$ because $P_i\mid b^kB$. For each possible list this requires $s$ to lie in at most one residue class modulo the order of $b$ modulo $U'$, which is at least $\log_b(U'+1)$. Choose $G$ so large that these possible classes together have density below $1/2$, then take $s$ arbitrarily large outside them.

Now each $P_i$ spans at most $M$ places and each $d_i$ at most $m+d+2$. Taking $G$ larger than their combined widths plus $2M$ at the outset, each $d_iP_i$ meets just one interval. Every interval is needed. Hence $e\ge m+1$, as required. Apply Proposition \ref{step} another $r-1$ times to obtain fixed delay $r$, increasing defect by less than one per step. Taking $d=\lfloor D\rfloor-r-1$ proves the saving assertion.

\subsection{One saving in base two}
For fixed $t\ge1$ put $u=2^s+7$, $a=2^tu-1$, $n=2^{k+1}a+2u$ and $L=k+s+2t+3$. For large $s$ and then large $k$,
\[
 c_2(2^hn)=L+h+3+\mathbf{1}_{h\le t}.
\]
Indeed $2(2^j+w)$ for fixed $w>0$ and large $j$ has stable and ordinary cost $j+1+s_2(w)$. All multipliers in \eqref{path} are powers of two, so the discarded operands cost at least the digit sum of the lower block, matching Horner. Indeed $s_2(x)\le c_2(x)$ for positive even $x$ since $x\le2^{c_2(x)}$, and binary shifts preserve digit sum. Apply this with $w=7\cdot2^t-1$ of weight $t+2$. The upper block costs $L+h$. Horner adds four, and
\[
 2^{t+1}n=(2^{k+t+1}+2)(2a)+4
\]
gives the improved bound from shift $t+1$ on.

Suppose the deleted addends cost at most three. The last multiplier is $2^v$ since $(a,u)=1$, and $v\le h$ since the addends are even. Divide the lower block by $2^{v+1}$. We obtain $u2^{h-v}$ as a sum of terms $(d_i/2)(P_i/2^v)$, with successive multiplier ratios either one or even and odd parts dividing $a$. One addend is impossible by size. With two, the coefficients are $(1,1),(2,1)$ or $(1,2)$. The first two force $h=v$ and the odd part of $u-1$ to divide $a$, impossible since $(a,u-1)\mid2^t-1$. The last requires the multiplier ratio $2(u2^i-1)$ with $i=h-v-1\ge0$. At zero the same contradiction applies, and for $0<i<t$ division of $a$ by $u2^i-1$ leaves remainder $2^{t-i}-1$. This excludes the last case for $h\le t$.

With three addends all coefficients are one. Write $u2^{h-v}=QR+Q+1$. If $Q=1$ this reduces to the preceding case. Otherwise $Q$ is even, $h=v$ and $u-1=Q(R+1)$. If $R=1$ use the odd part of $u-1$ again. Otherwise $R$ is even, $v_2(Q)=1$ and $Q\le2(2^t-1)$ by the gcd bound. For fixed such $Q$, the odd part of $(2^s+6-Q)/Q$ tends to infinity since $Q=6$ cannot divide $2^s+6$. Yet it divides $2^t(Q+1)-1$ by substitution in $a$. This proves the formula. Delay one follows by shifting an example of delay two.

\section{Exponential delay for prime powers}
We keep the notation of the preceding section. Let $b=p^a$ with $p$ prime. The next construction forces a formula to produce a long string of digits $b-1$ until a large denominator has been cleared. For an integer $d\ge1$ put $t=4^d$ and
\[
 q_i=\sum_{j=0}^3 b^{j4^{i-1}},\quad
 F=1+(b-1)(1+X_0)\prod_{i=1}^d(X_i+q_i),\quad
 n=b^{1-t}F(b^{e_0},\ldots,b^{e_d}).
\]
Choose $e_0>t$ and each successive exponent sufficiently large relative to the preceding ones. As $\prod q_i=(b^t-1)/(b-1)$, $v(n)=1$. Writing $S=\sum e_i$, Horner gives cost at most $e_i+5$ for $b(b^{e_i}+q_i)$, $i\ge1$. Multiply these factors by $b(1+b^{e_0})$ and $b(b-1)$ and add $b^{d+2}$. The resulting $b^{t+d+1}n$ costs at most $S+6d+b+3$, so its defect is at most $5d+b+1$.

\subsection{Lifting the equality}
Fix a defect bound $R$ and $0\le h<t$. Write $\alpha=b^{h+1-t}$. Any optimal formula of defect at most $R$ for $b^hn$ gives an identity of Laurent polynomials for $\alpha F$ over $\mathbb Z[1/b]$, with each power in \eqref{tree} replaced by $b^r X^\nu$. Order vectors by the last coordinate at which they differ. Every term of every subexpression has nonnegative vector in this order.

To see this, expand the tree. Each exponent lies a bounded distance from a subset sum of the $e_i$ by the carry bound, including the bounded shifts coming from coefficients on either side. The bounds depend on $R,b,d$, never on the $e_i$. The sum of the tree parameters and that sum minus any nonroot subtree sum both occur. Subtracting recovers each parameter as $r+\nu\cdot e$ with bounded integer offsets and vectors. There are finitely many possible vectors even after expansion. Choose $e_0$ large and each subsequent $e_i$ larger than a sufficiently large multiple of $1+\sum_{j<i}e_j$. Then the sign of any nonzero vector difference in these finite lists determines the sign of the numerical difference despite all offsets. In particular negative vectors are impossible in subexpressions, and different vectors in the full expansion cannot exchange carries. Dividing each block by its common power gives the Laurent identity. The choices work simultaneously for the finitely many shifts.

\subsection{Removing the two lowest terms}
Put $P=\alpha(b-1)\prod_{i=1}^d(X_i+q_i)$ and $P_0=\alpha(b^t-1)$. The polynomial
\[
 PX_0+P+\alpha-C
\]
is irreducible over the rational Laurent ring whenever $C\ne\alpha$. Its two coefficients in $X_0$ are coprime, and localization inverts only monomials. Start at $C=0$. In the root product exactly one factor is a nonunit, of the form $F_w+d_w$. All other factors combine to a monomial $mX^\nu$. Remove $mX^\nu d_w$ and descend into $F_w$, retaining the multiplier. This always removes a lowest term because all vectors inside $F_w$ are nonnegative in the chosen order.

While the constant remains, every removal is constant. The first is at least $b$, being an actual product of a positive integer and an allowed addend. Thus the cumulative $C$ cannot equal $\alpha\le1$. Descent must exhaust the constant since the tree is finite. After removing a further $C_1X_0$ the remainder is
\[
 (P-C_1)X_0+P-P_0.
\]
Until $C_1=P_0$ this is again irreducible, with lowest term at $X_0$. Thus descent must remove all of $P_0X_0$.

The highest coefficient remains $\alpha(b-1)$ throughout. Each multiplier coefficient $m$ divides it in $\mathbb Z[1/b]$, by multiplication of leading terms. Hence $m=b^zp^ru$ with $z\in\mathbb Z$, $0\le r<a$ and $u\mid b-1$. The coefficients removed at $X_0$ sum to $P_0=\alpha(b^t-1)$. Multiply them all by the same sufficiently large power of $b$ to clear denominators. Their sum now has digit sum $(b-1)t$, while each scaled coefficient $md_w$ contributes digit sum $O_b(c(d_w))$ by digit length. The removed addends are distinct occurrences. Consequently
\[
 (b-1)t=s_b(b^t-1)\ll_b\sum_w c(d_w)\ll_b R.
\]
Choose $R$ a sufficiently small positive multiple of $t$ before choosing the exponents. No shift below $t$ can have defect at most $R$, whereas shift $t+d+1$ has defect at most $5d+b+1$. Thus $K\ge t$, and some single drop is $\gg_b t/(d+2)$. Taking $d=\lfloor(D-b-1)/5\rfloor$ completes Theorem \ref{zhangmain}.

\section{Defect sets in Zhang's model}
We now allow any base $b\ge2$. The copying construction of Proposition \ref{step} approximates a stable defect plus one from below. The tree representation gives the converse description of all limit points. Let $\mathcal D,\mathcal S$ be the sets of ordinary and stable defects. The following is the counterpart for Zhang's model of the structure studied in \cite{aa} for ordinary integer complexity.
\begin{theorem}
Both sets are well ordered of type $\omega^\omega$. Their common closure satisfies
\[
 C=\bigsqcup_{j\ge0}(\mathcal S+j),\qquad C^{(r)}=C+r
 \quad(r=0,1,\ldots).
\]
In particular the Cantor--Bendixson rank of $\delta(n)$ in $C$ is $\Delta(n)$.
\end{theorem}
\begin{proof}
For a convergent sequence of distinct ordinary defects fix a tree \eqref{tree} along a subsequence and let each parameter be constant or tend to infinity. The root exponent cancels in $F_{\mathrm{root}}/b^{\sum e_v}$, so some nonroot parameter diverges. Only terms containing every diverging power survive in this ratio. Delete $d_w$ whenever the subtree at $w$ contains such a power, then replace each diverging exponent by one. The resulting formula of value $N$ and cost $L$ gives limiting defect $D(N)+L-c_*(N)+A$, where $A\ge1$ is the cost deleted. Conversely Proposition \ref{step} gives stable defects $D(n)+1-\log_b(1+b^{-k})$ tending strictly increasingly to $D(n)+1$. Since $\mathcal S\subset\mathcal D\subset\mathcal S+\mathbb N_0$, these inclusions give the closure and derivative identities by iteration. Two stable defects differing by an integer agree, since the inputs differ by a power of $b$. This proves disjointness and the rank assertion.

Each tree gives a nondecreasing function of the nonroot parameters, hence no infinite descent by Dickson's lemma. Its image for $j$ parameters has type at most $\omega^j$. Indeed each strict initial segment ending at an attained value lies in finitely many slices with one coordinate smaller than the corresponding coordinate at that value. Induction and finite natural sums give type below $\omega^j$ for this segment. Each bounded interval needs only finitely many trees. This yields the upper bound $\omega^\omega$. The increasing approximations above give the reverse bound already in $\mathcal S$, by iterating them inside disjoint intervals approaching each successive integer.
\end{proof}

\section{Ordinary complexity in Zhang's model}
Zhang's conjectured costs for $6^r$ and $10^r$ amount to saying that multiplying $r$ optimal formulas for the base gives an optimal formula for the power. A saving of just one leaf for one exponent gives a saving linear in $r$ by repetition. We first exhibit such exponents, then turn to bounds valid across all multiples of $b$.

\subsection{Counterexamples to Zhang's Conjecture 2}
Since $6=2+2^2$ and $10=2+2^3$, we have $c_2(6^r)\le3r$ and $c_2(10^r)\le4r$. Zhang \cite[Conjecture 2]{zhang} conjectured equality in both bounds, with each additional factor of two costing one more leaf.

\begin{theorem}\label{powers}
For $m\ge0$ and $r\ge1$,
\begin{align*}
 c_2(2^m6^r)&\le m+3r-\lfloor r/16\rfloor,\\
 c_2(2^m10^r)&\le m+4r-\lfloor r/10\rfloor,\\
 c_2(2^m18^r)&\le m+5r-\lfloor r/8\rfloor.
\end{align*}
\end{theorem}

\begin{proof}
To find a short formula for $2^r q^r$ with $q$ odd, factor $q^r-1=2^s d_1\cdots d_j$ with the $d_i$ odd. Then
\[
 2^r q^r=2^{r-1}\left(2+2^{s+1-j}\prod_{i=1}^j(2d_i)\right)
 \qquad(j\le s+1).
\]
Thus we can distribute the factors of two in $2(q^r-1)$ to make each odd factor an admissible input. Omit factors with exponent zero. In searching over $r$ we favoured divisors of the form $1+2^a$ or $1+2^a(1+2^k)$, since subtracting one and removing powers of two then reduces them to one in at most two steps. This gives
\begin{align*}
 3^{16}-1&=2^6\cdot5\cdot17\cdot41\cdot193,&
 5^{10}-1&=2^3\cdot3\cdot521\cdot781.
\end{align*}
Hence
\begin{align*}
 6^{16}&=2^{15}(2+2^3\cdot10\cdot34\cdot82\cdot386),\\
 10^{10}&=2^9(2+2\cdot6\cdot1042\cdot1562).
\end{align*}
Use $82=2+2^3\cdot10$ and $386=2+2^6\cdot6$. The first cost is at most $15+1+3+4+6+8+10=47$. Using $130=2+2^7$ twice, in $1042=2+2^3\cdot130$ and $1562=2+2\cdot6\cdot130$, gives $9+1+1+3+12+13=39$. Removing eight outer factors of two from the first formula gives $18^8$ at cost $39$. Multiply independent blocks and use the elementary formulas for the remaining factors.
\end{proof}

\emph{Other powers and bases.} This answers Zhang's Question 4 negatively for three values of $u$ in $(2^u+2)^r$. For Question 2 in variable base, take $q,t\ge2$ and $b=q^t-1$. Then
\[
 c_b(b^m(qb)^t)=m+t+2.
\]
Indeed $b^{m+t-1}(b+b^2)$ has this cost and exceeds $b^{m+t+1}$. Taking $q=2$, $t\ge3$, or $q=3$, $t\ge2$, disproves the respective formulas in infinitely many bases.

\subsection{Replacing ones by twos (Question 5)}
Zhang's Question 5 asks whether an optimal formula in ones, with additive blocks of at most three ones, remains optimal after replacing each one by two. TrureTuring \cite{replace} gives two optimal formulas for $11$ with different outcomes. For $3^r$ every optimal formula wastes at least $\lfloor r/16\rfloor$ leaves after replacement.

Indeed the maximum value with $k$ ones is at most $3^{k/3}$ by Selfridge's bound \cite{az}. Equality for $k=3r$ forces a product of triples. For $r\ge2$ a sum with child costs $i,j\ge2$ has relative size at most $2\cdot3^{-2/3}<1$, and $1+3^{r-1/3}<3^r$ handles a unit child. At a product both children attain equality and their costs are multiples of three by integrality. The base case is $1+1+1$. Thus replacement always gives $6^r$ with $3r$ leaves, and Theorem \ref{powers} applies.

\subsection{Logarithmic bounds (Question 1)}\label{ordinary}
Write $c=c_b$ and $s=s_b$. Zhang's Proposition 1 gives $\log_b n\le c_b(n)\le b\log_b n-1$. The lower bound is exact on powers. In answer to Question 1 we improve it on a set of relative density one and improve the upper bound for all sufficiently large inputs.

\begin{theorem}\label{bounds}
For fixed $b\ge2$, all but $O_b(X^{1-\eta_b})$ positive multiples of $b$ up to $X$ satisfy $c_b(n)>1.04\log_b n$, for some $\eta_b>0$. Put
\[
 A_b=\limsup_{\substack{n\to\infty\\b\mid n}}\frac{c_b(n)}{\log_b n}.
\]
Then $A_2<1.465$, $A_3<1.930$ and $A_b<(b+1)/2$ for every $b$. As $b$ grows, $A_b\asymp\log b$.
\end{theorem}

\begin{proof}
Put $L=\log_b X$. An exception has defect at most $0.04L$. In \eqref{tree} the number $j$ of edges is at most $\alpha L$, where $\alpha=0.1$ for $b=2$ and $\alpha=0.11$ otherwise. Indeed $j\kappa\le0.04L$, with $\kappa=\log_2(4/3)$ in base two and $\kappa\ge1-\log_3 2$ otherwise. Moreover $\sum_w(c(d_w)-1)\le0.04L$ by the defect increment at each sum. There are at most $4^j$ plane rooted trees, at most $2^{j+\lfloor0.04L\rfloor}$ choices of the costs by weak compositions, and at most $8^{\lfloor0.04L\rfloor}$ choices of the frozen formulas. Indeed a formula with $t$ leaves has at most $4^{t-1}$ binary shapes and $2^{t-1}$ labellings. The $j+1$ exponents sum to at most $L$ by the full term, giving at most $\binom{\lfloor L\rfloor+j+1}{j+1}$ choices. By Stirling's formula the logarithm of the count divided by $L$ is at most
\[
 \alpha\ln8+0.04\ln16+(1+\alpha)\ln(1+\alpha)-\alpha\ln\alpha+o(1)<\ln b.
\]

\emph{From a mean digit cost to a uniform bound.}
Fix a radix $M\ge2$. Suppose a formula takes $bY$ to $b(MY+r)$ using its input once and $w(r)$ further leaves, for each $0\le r<M$. Then
\begin{equation}\label{average}
 A_b\le\frac{\sum_{r=0}^{M-1}w(r)}{M\log_b M}.
\end{equation}
We use the digit averaging argument of Konyagin and Oganesyan \cite[proof of Theorem 3, (5)--(8)]{ko}. Both factors in the final multiplication must now be multiples of $b$. Write $n=bN$, $S=\lfloor N/b\rfloor$, $H=\lceil\exp((\ln S)^{4/5})\rceil$. For $H\le k<2H$ put $Q=\lfloor S/k\rfloor$. Then
\[
 n=(bk)(bQ)+b(N-bkQ),\qquad 0\le N-bkQ<bk.
\]
The multiplier and nonzero remainder cost $O_b(\log H)$ by Horner's rule.

For clarity, the discrepancy estimate used here, with $p=\lceil\ln S\rceil$, applies when $p^3<M^j$ and $\sqrt2 M^jH^5\le S$. The fractional parts of $Q/M^j$ as $k$ varies have discrepancy
\[
 \ll p^{-1}+(\ln p)\exp(-c(\ln H)^3/(\ln S)^2)=o(1).
\]
Their first base-$M$ digits are the digits of $Q$ at position $j-1$. Thus each such position has mean cost $\sum w(r)/M+o(1)$ uniformly. Only $O_M(\log H+\log p)$ positions up to $\lfloor\log_M S\rfloor$ are excluded. Ignore leading zeros and initialize the first nonzero digit at bounded cost. Averaging the total and taking a minimizing $k$ proves \eqref{average}.

For $b=2,3$ set $M=6b^{k-1}$ with $k=16,9$, respectively. For each digit $r$ use $k-1$ ordinary radix-$b$ steps and one radix-six step in the cheapest order. An ordinary digit $t$ costs $1+t$. The other step costs $6/b$ for multiplication and at most $v_t$ for the addition of $bt$, where
\[
 (v_0,\ldots,v_5)=(0,1,2,3,3,4)\quad\text{or}\quad(0,1,2,2,3,4)
\]
respectively. A zero addend is omitted. Placing $i$ ordinary steps after the special one gives
\[
 w(r)=k-1+6/b+\min_{0\le i<k}
 \left(s(r\bmod b^i)+v_{\lfloor r/b^i\rfloor\bmod 6}
 +s(\lfloor r/(6b^i)\rfloor)\right).
\]
Summing gives $5\,064\,450$ and $731\,682$, respectively, yielding the stated bounds. Run the \suppfile{stabilization-integer-complexity/verify_zhang.py}{Python verifier} (\texttt{anc/verify\_zhang.py}) with Python 3 to reproduce these sums and check the three block formulas in Theorem \ref{powers}.

For $b\ge4$ take $M=b^5$. Five ordinary steps have mean cost $5(b+1)/2$. At $r=b(b^4-1)$ they cost $5+4(b-1)$. Instead multiply by $b^5$ and add
\[
 br=\big(b(b^2-1)\big)\big(b(b^2+1)\big).
\]
The factors cost at most $1+2(b-1)$ and $4$ by Horner's rule. This saves $2b-7>0$ on one digit, enough for strictness.

\emph{Dependence on the base.}
Counting all formulas of at most $t$ leaves gives $O(8^t)$ values, so $A_b\ge\log_8 b$. For the reverse bound write each digit of $n$ in binary, with $d=\lceil\log_2 b\rceil$ bits. Collect terms with the same bit index $u$, $0\le u<d$. Those at positions $i>u$ contribute
\[
 (2b)^u\sum_{i=u+1}^{\lfloor\log_b n\rfloor}\epsilon_{iu}b^{i-u},
 \qquad \epsilon_{iu}\in\{0,1\}.
\]
Omit empty rows and the unit factor. Each row costs at most $2u+2(\lfloor\log_b n\rfloor-u)$ since $2b=b+b$. All omitted low positions together contribute a multiple of $b$ bounded in terms of $b$ alone. Hence $A_b\le2d$.
\end{proof}

\appendix
\section{Ternary expansions and decision problems}
We return to the classical costs $f=c,c_1$. The argument of Section \ref{blocks} used a quantitative bound on the gap between two blocks. For a fixed number of nonzero digits, the finite list of trees in Section \ref{small} gives another way to determine the cost.

\subsection{Separated ternary digits}
Consider $n=\sum_{i=0}^s a_i3^{k_i}$ with $s\ge1$, fixed positive $a_i$, $0=k_0<\cdots<k_s$. Ternary Horner expansion bounds the defect of every optimal formula for $3^hn$ independently of $h$ and the gaps. In \eqref{tree} the full monomial has exponent $S=\sum e_v$. Omitting one subtree gives exponent $S-\sum_{v\text{ in subtree}}e_v$. Each monomial occurs positively. Expanding coefficients and carrying shows that each exponent lies within a bounded distance of some $h+k_i$. Hence $S=h+k_s+O(1)$ and each subtree sum is a difference of two such positions up to a bounded integer. In particular the root parameter, obtained by subtracting child sums from $S$, is $h$ plus an affine function of the $k_i$.

This gives a finite algorithm for all the normalized costs $f_h(n)-3k_s$. Enumerate the indicated offsets, recover every parameter by subtraction, impose nonnegativity and leaf bounds and test equality by carrying on both sides. The cost offsets are constant for each choice. All tests are linear, and only the lower bound on the root parameter involves $h$ after cancelling the common shift. In particular for two blocks the profile is eventually independent of $k_1$ uniformly in $h$, since $K$ is uniformly bounded.

\subsection{More than two blocks}
Suppose $s\ge1$ and $a_s=1$. If distinct unordered pairs of indices, repetitions allowed, have sums of positions separated by a sufficiently large constant, then
\[
 f_h(n)=3k_s+\sum_{i<s}s_3(a_i).
\]
In fact every subformula's exponents translate into the full expansion by choosing one term at each surrounding product. Thus they form groups of bounded diameter separated by arbitrarily large gaps. At a product, two factors with multiple groups would give four sums forming a parallelogram, with both extremes separated from the middle terms. This contradicts the pair assumption. At a sum the smaller side is bounded. Delete it whenever it is below the highest group, stopping at single groups. The surviving highest group costs at least $3(h+k_s)$. Its single-group multipliers divide that power of three and hence are powers of three. The discarded terms therefore cost at least the digit sum of the lower part. Horner expansion gives equality.

Without the pair assumption, take $m\ge2$ unit coefficients with widely separated positions from $0$ to $K'$. Then $f_*(n)\ge3K'+\lceil\log_2 m\rceil$. Indeed the same pruning retains the highest group at products by retaining both highest groups, since a lower choice loses more than the combined widths. The number of groups at a product is at most the product of the counts, and at a sum increases by at most one. Thus $j$ deletions allow at most $2^j$ groups. For $m=2^r$ equality requires every deleted summand to be one and every sum to join two single groups. All single groups retained in the highest product divide a power of three. The formula is therefore a power of three times $r$ binomials $3^{d_i}+1$, whose subset sums must be distinct. Conversely if the positions are exactly these distinct subset sums, the product attains equality already at shift zero.

\subsection{Polynomial values}
Let $P$ have integer coefficients, degree $d$, positive leading coefficient and a negative coefficient. In either model,
\[
 \liminf_{k\to\infty}\frac{f_*(P(3^k))-3dk}{\log_2 k}
 =\liminf_{k\to\infty}\frac{f(P(3^k))-3dk}{\log_2 k}=1.
\]
The lowest negative coefficient forces a borrow leaving $k-O(1)$ consecutive ternary twos. Apply Theorem \ref{digit}. For the reverse inequality choose a large fixed integer $A$ so $P=(X-A)Q+P(A)$ with $Q$ positive coefficientwise by synthetic division. Horner gives $f(Q(3^k))\le3(d-1)k+O(1)$. Choose $3^u>A$ and write $3^k-A=3^u(3^{k-u}-1)+(3^u-A)$. For $R_j=(3^j-1)/2$, the identities $R_{2j}=R_j(3^j+1)$ and $R_{2j+1}=3R_{2j}+1$ starting at $R_2,R_3$ give
\[
 c_1(3^j-1)\le3j+\lfloor\log_2 j\rfloor+s_2(j)-2.
\]
Take $k-u$ a power of two. For $3^j-1$ itself the excess over $3j+\log_2 j$ is eventually constant along $j=m2^r$ for fixed $m$. It is bounded below by the digit estimate and nonincreasing by the doubling factorization, with changes in integer steps. In the restricted model add the fixed constants by increments.

\subsection{Decision procedures}
For $n>1$, deciding $f(n)\le t$ or $f_*(n)\le t$ is fixed-parameter tractable in $r=\max(0,t-\lfloor3\log_3 n\rfloor)$. The case $n=1$ is immediate. For stable cost try $h\ll2^r$ by Section 2. In \eqref{tree} enumerate tree types for budget $r+1$. Every full or omitted exponent is within a computably bounded distance of a nonzero digit position of $3^hn$, by the carry argument. The number of positions is bounded in terms of $r$ or the answer is negative. Enumerating these choices recovers all parameters, leaving polynomial-time evaluation in the input length with parameter-dependent overhead.

Even for unrestricted binary inputs the stable decision belongs to $\mathrm{MA}$. Above a binary Horner bound accept immediately. Otherwise $r=O(\log n)$, so $h$ has polynomial bit length. In a witnessing tree each frozen summand has logarithm $O(r+1)$ and admits a formula of that size. The tree and all binary exponents have polynomial descriptions. Check costs and syntax deterministically, and equality to $3^hn$ by modular evaluation at a random prime. Indeed repeated squaring gives a circuit of polynomial size $s$, so a nonzero difference has at most $2^{O(s)}$ distinct prime divisors. Sample uniformly in a sufficiently long $O(s)$-bit interval until a prime is found, testing primality in polynomial time and rejecting on timeout after $O(s)$ trials. The prime number theorem makes both error probabilities arbitrarily small with suitable constants.

\end{document}